\documentclass[11pt,a4paper]{article}
\usepackage[textwidth=151mm,top=24mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem}
\usepackage{algorithm,algpseudocode,tikz}
\usepackage[hidelinks,bookmarksnumbered,unicode]{hyperref}
\hypersetup{pdftitle={Online Throughput with Arbitrary Slack and D-Benevolent Weights},
  pdfauthor={Zheyu Zhou},pdfsubject={Single-machine scheduling with restarts},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\id}{\mathrm{id}}
\newcommand{\E}{\mathbb E}
\newcommand{\best}{\operatorname{best}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.05em:#1}}
\newcommand{\room}[1]{\par\ifdim\pagegoal<\maxdimen
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi\fi}
\setlist[enumerate]{leftmargin=1.9em,topsep=4pt,itemsep=3pt,parsep=0pt}
\title{Online Throughput with Arbitrary Slack\\and D-Benevolent Weights}
\author{Zheyu Zhou\\[2pt]
  \small Department of Mechanical \& Industrial Engineering, University of Toronto}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}\vspace{10pt}
    {\large\@author\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We study online scheduling on one machine to maximize the total weight of jobs completed by their deadlines. Each job reveals its length, weight and deadline at release. An interrupted job must restart from scratch. For D-benevolent weights, given by a positive nonincreasing function of processing time, Borodin, He and Mottu give a deterministic algorithm that earns at least $1/5$ of the offline optimum. Zhou and Li obtain $1/4$ when latest start times are nondecreasing in release time and show that no deterministic algorithm can do better even with equal slack.

We prove that the optimal deterministic ratio is $1/4$ for arbitrary nonnegative slacks. A new job may have to start before the running job finishes, even when the running job can wait for the new one. Our algorithm uses the displaced job's weight to decide when to switch again.

With one fair random bit, we give an algorithm guaranteeing $1/3$ in expectation on every fixed input. Both guarantees require only that shorter jobs be no lighter, allowing different weights at equal processing times. The ratio $1/3$ is tight for our pair of policies. The optimal one-bit ratio remains between $1/3$ and $1/2$ for both weight classes.
\end{abstract}

\section{Introduction}\label{sec:intro}
Jobs arrive over time on a single machine. At its release time $r_j$, job $j$ reveals its processing time $p_j$, which we call its length, its weight $w_j$ and its deadline $d_j$. The machine can interrupt a job and later restart it from scratch. To earn $w_j$, it must run $j$ without interruption for $p_j$ units of time by $d_j$. Thus the job can start or restart at any time in $[r_j,\ell_j]$, where $\ell_j=d_j-p_j$ is its \emph{latest start}. The difference $\ell_j-r_j$ is its \emph{slack}. Without knowing future arrivals, how much of the total weight completed by an optimal offline schedule can we guarantee?

We study inputs on which shorter jobs are no lighter. Consider a job $A$ of length~$6$ and weight~$2$ that starts at time~$0$ and has latest start~$9$. At time~$4$ a job $B$ of length~$5$ and weight~$3$ arrives and must start immediately. Continuing $A$ loses $B$. Switching to $B$ delays the next completion from time~$6$ to time~$9$, but we can then restart $A$ and earn both weights. If instead $B$ had a latest start at least as late as $A$'s, we could finish $A$ first and still start $B$.

Woeginger~\cite{W} introduces \emph{D-benevolent weights} for jobs of zero slack. On each input there is one function $f$, positive and nonincreasing on $(0,\infty)$, such that $w_j=f(p_j)$ for all $j$. We set $f(0)=0$ as usual. The algorithm learns weights at release and is not given $f$. The worst case ranges over both the function and the jobs.

For arbitrary slack and D-benevolent weights, Borodin, He and Mottu~\cite[Algorithm~3 and Theorem~12]{BHM} give a deterministic algorithm guaranteeing $1/5$. At threshold two, their algorithm switches for an earlier finish or for more than twice the current weight. Neither test calls for a switch in our example. They ask whether the guarantee can be improved and how much one bit of randomness can help~\cite[Section~8]{BHM}. Zhou and Li~\cite[Theorem~7]{ZL} prove a $1/4$ guarantee with these two tests when
\[
 r_i<r_j \quad\Longrightarrow\quad \ell_i\le\ell_j .
\]
They also show that no deterministic algorithm guarantees more than $1/4$ even when all jobs have the same positive slack. This leaves a gap between $1/5$ and $1/4$ for arbitrary slack~\cite[Table~4]{ZL}.

\subsection{Our results}\label{sec:results}
Write $\D$ for the D-benevolent inputs and $\M$ for the inputs satisfying
\begin{equation}\label{eq:order}
 p_i<p_j \quad\Longrightarrow\quad w_i\ge w_j .
\end{equation}
The latter condition, also considered by Zhou and Li~\cite[Section~5]{ZL}, allows jobs of equal length to have different weights. We allow arbitrary nonnegative slacks in both classes. Write $\OPT(I)$ for the maximum weight an offline schedule can earn on input $I$ under the same restart rule. The \emph{strict competitive ratio} is the infimum of the online reward divided by $\OPT(I)$ over nonempty inputs $I$. For a randomized algorithm we take the expected reward on each fixed input before taking the infimum. There is no additive term.

\begin{theorem}[Deterministic scheduling]\label{thm:det}
For every input $I\in\M$, Algorithm~\ref{alg:retain} earns at least $\OPT(I)/4$. The optimal deterministic ratio is $1/4$ on each of $\D$ and $\M$.
\end{theorem}

Our algorithm keeps one additional number. When it interrupts $A$ to run $B$ in the example, it records the weight of $A$. If a third job comes along, switching again may leave too little time to restart $A$. We use the recorded weight to decide how heavy this third job must be to justify the switch. If the third job would finish earlier, we can switch without giving up the opportunity to restart $A$.

A \emph{one-bit algorithm} chooses between two deterministic online policies with a fair coin before the first arrival. The input is fixed independently of the coin. The algorithm follows the chosen policy throughout the input. Each policy can simulate both schedules.

\begin{theorem}[One fair bit]\label{thm:bit}
For every input $I\in\M$, Algorithm~\ref{alg:pair} earns at least $\OPT(I)/3$ in expectation. Its strict ratio is $1/3$ on each of $\D$ and $\M$. No one-bit algorithm guarantees more than $1/2$ on $\D$, even for the fixed function $f(p)=e^{-p}$ on positive lengths.
\end{theorem}

The two schedules make different comparisons. One tries to finish a job as early as possible, taking the work already done into account. The other chooses by full length, breaking ties in favor of heavier jobs. The two schedules can complete the same job at different times. If the offline schedule starts this job in between, only one schedule can still start it. We count the offline job twice, once for each schedule, and charge one copy to the completion that has already occurred. The main step is to assign all remaining copies so that each online completion pays for at most three copies of no greater weight.

For each target above $1/2$ and each $\eta>0$, we construct a finite menu of zero-slack inputs with longest-to-shortest length ratio at most $1+\eta$. Even if the menu is known, every pair falls short of the target in expectation on some input from the menu. Determining the optimal one-bit ratio remains open for both classes.

\subsection{Related work}
We state all guarantees as fractions of the offline optimum. A competitive factor $c\ge1$ in the convention $\OPT\le c\,\E[\ALG]$ corresponds to a guarantee of $1/c$ here.

\paragraph{Fixed intervals.}
A job of zero slack, also called a \emph{tight} job, can earn its weight only on the interval $[r_j,d_j)$. For arbitrary weights and lengths, even a randomized algorithm cannot guarantee a positive constant fraction on such inputs~\cite{CI}. Woeginger~\cite{W} gives a deterministic $1/4$ guarantee for D-benevolent intervals. Epstein and Levin~\cite{EL} give randomized algorithms for these intervals with guarantees of about $1/3.22745$ using one bit and $1/2.4554$ with unrestricted randomness. Fung, Poon and Zheng~\cite[Section~3.4, Theorem~3.4]{FPZ} obtain $1/2$ with one fair bit. Their algorithm divides time into slots. During a slot one schedule can finish an interval started in the preceding slot while the other chooses among new intervals. A new interval can advance the end of the slot. We use this idea in Section~\ref{sec:pair}. With slack, a job from an earlier slot can still compete with new arrivals, and the two schedules can have different sets of such jobs.

\paragraph{Restarts.}
For unit weights and arbitrary lengths, Hoogeveen, Potts and Woeginger~\cite{HPW} show that shortest remaining processing time attains the optimal deterministic ratio of $1/2$. For equal lengths and unit weights, Chrobak, Jawor, Sgall and Tich\'y~\cite{CJST} give a nonpreemptive algorithm guaranteeing $3/5$ with one fair bit and prove that the optimal deterministic ratio with restarts is $2/3$. Goldwasser and Misra~\cite{GM} give a potential function proof of the latter guarantee. For equal lengths and arbitrary weights, Fung, Poon and Zheng~\cite[Section~4, Theorem~4.1]{FPZ} give a one-bit $1/3$ guarantee with restarts. Theorem~\ref{thm:bit} gives the same guarantee when lengths vary subject to~\eqref{eq:order}. Their equal-length proof pairs slots according to the charges they receive. Our proof tracks which schedule has completed each job at the time the offline schedule starts it.

\paragraph{Upper bounds for one bit.}
Fung, Poon and Zheng~\cite{FPZ07} give a $1/2$ upper bound for a fair choice between two schedules on equal-length intervals. They extend it to arbitrary probabilities in~\cite[Theorem~5.1]{FPZ}. Their hard instances use different weights at the same length, so the bound already applies to $\M$. In $\D$, equal-length jobs have equal weight. Section~\ref{sec:upper} gives a direct construction in $\D$ with a single decreasing weight function for all target ratios.

\subsection{Model and notation}\label{sec:model}
An input consists of finitely many distinct jobs with real data $r_j\ge0$, $p_j>0$, $w_j>0$ and $\ell_j\ge r_j$. Each job has a distinct identifier $\id_j$ revealed with its data. The machine is initially idle and processes at most one job at a time. A successful attempt starting at $u$ occupies $[u,u+p_j)$. The job earns its weight once. A running job can continue past $\ell_j$. At a common event time we first credit all completions, then reveal the entire batch of arrivals, and then make decisions. In particular a job may start at its latest start just as another job completes.

An online policy uses only the time, its own state, the jobs revealed so far and any explicitly announced information. We allow idling and voluntary interruptions at arbitrary real times, provided the execution is well defined. Our algorithms act only at releases and completions, including simulated completions in Algorithm~\ref{alg:pair}. We impose no such restriction on the offline schedule or on the policies in the upper bounds. We may delete all unsuccessful offline attempts without changing the time of any successful attempt. From now on, an \emph{offline start} means the start of such a successful attempt, and $u_J$ denotes this time for job $J$.

A job is \emph{available} in a schedule at $t$ if it has been released, has not been completed in that schedule and satisfies $t\le\ell_j$. This definition concerns starting from scratch, even for a job in service. The \emph{projected finish} of an attempt is the time at which it will finish if uninterrupted. Order jobs by the lexicographic key
\[
 k_j=(p_j,-w_j,\id_j),\qquad i\preceq j\ \ \text{if}\ \ k_i\le_{\rm lex} k_j .
\]
On $\M$, $i\preceq j$ implies both $p_i\le p_j$ and $w_i\ge w_j$. For unequal lengths this follows from~\eqref{eq:order}, and for equal lengths it follows from the second component of the key. Thus the first job in this order is both shortest and heaviest. By the contrapositive of~\eqref{eq:order}, $w_i>w_j$ implies $p_i\le p_j$. Equal lengths alone give no weight comparison.

Both algorithms can be implemented with $O(n^2)$ arithmetic operations and comparisons and $O(n)$ stored numbers for $n$ jobs, without knowing $n$ in advance. There are at most $n$ arrival batches and at most $n$ completions per schedule. At each event we can scan the released jobs. For rational data this takes polynomial time in the input size. Each event time is a release time plus a sum of at most $2n$ processing times, and the weight tests use a constant number of input weights.

\section{The optimal deterministic ratio}\label{sec:det}
We first describe where the ordering of latest starts enters the $1/4$ guarantee of Zhou and Li~\cite[Appendix~E.1]{ZL}. Suppose the online algorithm completes $A$ at time $F$, and the offline schedule starts $A$ at or after $F$. We would like to charge $A$ to its own completion. But the offline schedule may also start a heavier job $X$ during the online attempt on $A$. If $X$ arrives during this attempt and strictly after $A$'s release, ordered latest starts imply $\ell_X\ge\ell_A\ge F$. Thus an online algorithm that kept running $A$ still has a job of weight at least $w_X$ to start at $F$.

For arbitrary slacks we may have $\ell_X<F$. What remains true is that if the offline schedule runs $X$ before $A$, it must finish $X$ by $\ell_A$. Thus if $X$ arrives during the attempt on $A$, we could run $X$ immediately and still restart $A$. Our algorithm uses this observation twice. It makes the switch when the weight of $X$ justifies it. When it keeps $A$, we show that either the charge for $X$ is small enough or some job at least as heavy as $X$ is still available at $F$.

\subsection{When to interrupt a job}
Suppose $A$ is running, has weight $W$ and would finish at $F$. Let $B$ be the first available job other than $A$ in the order $\preceq$, and let $G=t+p_B$. If $\ell_B<F\le G\le\ell_A$, then $B$ cannot wait for $A$, but $A$ can wait for $B$. When we switch for this reason, we \emph{save} the weight $W$ of $A$ in a variable $v$.

As long as subsequent switches only move the projected finish earlier, $A$ will still be available at the next completion. A switch that delays the finish may lose this option. To account for this loss we add $v$ to the usual threshold $2W$ for a switch based on weight alone. When only the current job can wait, we use the smaller threshold $W+v$ and replace the saved weight by $W$. Section~\ref{sec:account} derives the two thresholds from the same inequality.

\begin{algorithm}[H]
\caption{Deterministic scheduling with one saved weight}\label{alg:retain}
\begin{algorithmic}[1]
\State At each event $t$, credit any completion and then reveal all arrivals.
\State Let $B$ be the first available job other than the running job in the order $\preceq$.
\If{there is no such $B$}
   \State Continue the current attempt or stay idle, and return.
\EndIf
\If{the machine is idle}
   \State Start $B$, set $v\gets 0$ and return.
\EndIf
\State Let $A$ be the running job, $W=w_A$, $F$ its projected finish and $G=t+p_B$.
\If{$w_B>2W+v$}
   \State Start $B$ and set $v\gets 0$. \Comment{Reset}
\ElsIf{$G<F$}
   \State Start $B$ and keep $v$. \Comment{Finish earlier}
\ElsIf{$w_B>W+v$ and $\ell_B<F\le G\le\ell_A$}
   \State Start $B$ and set $v\gets W$. \Comment{Save}
\Else
   \State Continue $A$ and keep $v$.
\EndIf
\end{algorithmic}
\end{algorithm}

The order of the tests matters. A reset clears $v$ even if $B$ finishes earlier. The test $\ell_B<F$ is strict because $B$ can start at $F$ when $\ell_B=F$. In contrast, $G=\ell_A$ suffices to save $A$. A saved job has no priority at the next decision. We only use its weight as a lower bound on what will be available.

\subsection{Charging offline starts}\label{sec:charges}
Fix an arbitrary nonempty input in $\M$ and an optimal offline schedule. A \emph{chain} starts when the algorithm dispatches a job after idleness or immediately after a completion, and ends at the next completion. It includes every interrupted attempt in between. Each chain ends since there are finitely many releases and the algorithm never interrupts an attempt without starting a replacement.

Let $H$ be the first weight in a chain, $W$ the completed weight and $Q$ the first weight in the next chain, or zero if there is no next chain. We will assign each offline job to a chain. If $C$ is the total weight assigned to the chain, it suffices to show
\begin{equation}\label{eq:chain}
 2H+C\le 4W+2Q .
\end{equation}
Indeed, the $2Q$ term for one chain cancels the $2H$ term for the next. This is why a heavy job available at a completion can help pay for the preceding chain.

Split a chain into \emph{groups} at every reset and every save. The new attempt belongs to the new group. Use half-open time intervals for both chains and groups. Within a group $v$ is constant and the projected finish never increases. The running weight never decreases throughout a chain, since a switch to finish earlier strictly shortens the full length and the other two switches strictly increase the weight. In particular, in a group with $v>0$ the job displaced by the save is lighter than every running job in the group. Its latest start is at least the group's initial projected finish. Since no switch within the group can select this lighter job, it stays available through the end of the group.

\begin{lemma}\label{lem:local}
At any real time $t$ at which a job $X$ is available, the algorithm is busy after its decisions. Its projected finish $F(t)$, running weight $W(t)$ and saved weight $v(t)$ satisfy
\[
 F(t)\le t+p_X,\qquad w_X\le 2W(t)+v(t).
\]
\end{lemma}
\begin{proof}
Whenever the algorithm starts an attempt, it chooses a shortest and heaviest waiting job. At a switch the displaced job is also no shorter and no heavier than the replacement. If the algorithm continues, the first two tests fail for the best alternative, giving both inequalities for it and hence for all alternatives. The running job itself satisfies the inequalities whenever it is available. Between events, jobs can only leave the available set and $t+p_X$ increases. A free machine starts a job whenever one is available.
\end{proof}

If the algorithm has already completed $X$ by $u_X$, charge $w_X$ to its own online completion. Call this an \emph{identity charge}. Otherwise charge $w_X$ to the group containing $u_X$. This is an \emph{ordinary charge}. Lemma~\ref{lem:local} ensures there is such a group.

\begin{lemma}\label{lem:group}
Consider a group ending at time $s$. Let its last attempt be on job $A$, starting at $a$, with weight $W$ and projected finish $F=a+p_A$. The group gets at most one ordinary charge. Its weight $x$, taken to be zero if there is none, satisfies $x\le 2W+v$. If $x>W$, the charged job $X$ satisfies
\[
             a<r_X\le u_X<s .
\]
\end{lemma}
\begin{proof}
An ordinary charge satisfies
\[
 u_X<s\le F\le F(u_X)\le u_X+p_X .
\]
The last two inequalities use the nonincreasing projected finish and Lemma~\ref{lem:local}. Thus every such offline attempt occupies the machine just before $s$. There can be only one, and its weight is at most $2W+v$ by the same lemma and monotonicity of the running weight.

If $x>W$, then $p_X\le p_A$. Hence $u_X\ge F-p_X\ge a$. If $r_X\le a$, job $X$ was available at $a$ since it was still uncompleted at $u_X$ and $\ell_X\ge u_X$. The algorithm could not have started the lighter job $A$ then, even if $X$ was the job displaced at $a$.
\end{proof}

A job $X$ that arrives during the last attempt on $A$ need not be the job the algorithm considers at $r_X$. This distinction matters when several jobs arrive together. The next lemma identifies what we can still use at the end of the group.

\begin{lemma}\label{lem:waiting}
In the notation of Lemma~\ref{lem:group}, suppose $x>W+v$ and $r_X+p_X\le\ell_A$. At time $s$, before the next dispatch, some waiting job has weight at least $x$ and is available.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:group}, $A$ continues at $r_X$. Let $Y$ be the best alternative then. Since $X$ is available, $w_Y\ge x$ and $p_Y\le p_X$. The algorithm did not switch to finish earlier, so
\[
 F\le r_X+p_Y\le r_X+p_X\le\ell_A .
\]
Since $w_Y>W+v$, the save test would have succeeded if $\ell_Y<F$. Thus $\ell_Y\ge F\ge s$. Job $Y$ is still waiting at $s$ because the machine has run $A$ throughout $[r_X,s)$.
\end{proof}

\subsection{Accounting for the saved weight}\label{sec:account}
Consider a group ending with a switch to $B$ of weight $U$. We first show that the ordinary charge $x$ of the group is at most $U$. At a reset, $x\le2W+v<U$ by Lemma~\ref{lem:group}. At a save, suppose instead that $x>U$. Then $x>W+v$ and $p_X\le p_B$. Since the save occurs at time $s$, we have
\[
 r_X+p_X\le r_X+p_B<s+p_B\le\ell_A .
\]
Lemma~\ref{lem:waiting} supplies an available alternative at $s$ heavier than $B$, contradicting the choice of $B$.

\begin{lemma}\label{lem:prefix}
For each group in a chain let $P$ be twice the first weight $H$ of the chain plus the ordinary charges of all strictly preceding groups in the chain. If the group's last weight is $W$ and its saved weight is $v$, then
\begin{equation}\label{eq:prefix}
             P\le 2W+v .
\end{equation}
\end{lemma}
\begin{proof}
In the first group $P=2H$ and $W\ge H$. Suppose~\eqref{eq:prefix} holds and the next group starts with weight $U$. Since $x\le U$, the quantity to bound in the next group is at most
\[
                P+x\le 2W+v+U .
\]
A reset requires $U>2W+v$, so the right side is less than $2U$. A save requires only $U>W+v$, which makes the right side less than $2U+W$. In this case $W$ is precisely the new saved weight. These inequalities prove~\eqref{eq:prefix} at the start of the next group, and the running weight can only increase within the group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det}]
Consider the last group of a chain. Its last job $A$ finishes at $F=s$ with weight $W$. The identity charge $e$ to this chain is either zero or $W$, since $A$ is the only job it completes. With $P$ and $x$ as in Lemmas~\ref{lem:prefix} and~\ref{lem:group}, the left side of~\eqref{eq:chain} is $P+x+e$. We also have $Q\ge v$. If $v>0$, the saved job is available at $F$, so the next chain starts immediately with weight at least $v$.

If $x+e\le 2W+v$, Lemma~\ref{lem:prefix} gives
\[
          P+x+e\le 4W+2v\le 4W+2Q .
\]
\room{10\baselineskip}
Otherwise $e=W$ and $x>W+v$, since $x\le 2W+v$. The identity charge means that the offline schedule starts $A$ at or after $F$. It starts $X$ before $F$, so it must finish $X$ before starting $A$. Consequently
\[
         r_X+p_X\le u_X+p_X\le u_A\le\ell_A .
\]
Lemma~\ref{lem:waiting} now gives $Q\ge x$. We obtain
\[
         P+x+e\le 3W+v+x\le 4W+2Q ,
\]
which proves~\eqref{eq:chain} in both cases. Summing over chains, every offline job is counted once, and we get
\[
        \OPT(I)+2H_1\le 4\ALG(I),
\]
where $H_1$ is the weight of the first job started. The empty input is immediate.

For the matching upper bound, fix any target $\alpha>1/4$ and any common slack $H_0>0$. Zhou and Li~\cite[Theorem~7 and Appendix~E.3]{ZL} construct one D-benevolent function and a finite tree of inputs of slack $H_0$. For every deterministic algorithm some leaf gives a ratio below $\alpha$. This holds even if the algorithm knows the function and tree in advance. Every leaf belongs to $\D\subseteq\M$, so the same upper bound applies to both classes with arbitrary slack.
\end{proof}

\section{Scheduling with one fair bit}\label{sec:pair}
The example in the introduction suggests another way to handle the choice at time~$4$. One schedule can keep $A$, which has only two units of processing left. A second schedule can start $B$, which is shorter when we compare the two jobs from scratch. The earlier finish limits how many jobs the offline schedule can start in the meantime. The second schedule tries to keep a job at least as heavy as each of those jobs. With restarts, a job that the offline schedule is about to start may already have been completed in the second schedule. We will use that earlier completion to pay for part of the job.

\subsection{The two schedules}
We simulate two schedules, called histories $0$ and $1$. Each has its own record of completed jobs. A job can run in both histories at once, but the physical machine follows just one history, chosen by the initial fair bit. All subsequent decisions in both histories are deterministic.

A \emph{slot} begins when at least one history has work after a completion, or when a release ends a period of joint idleness. It ends at the next completion in either history. At most one unfinished attempt remains at the start of a new slot. We call it the \emph{survivor}. Each history offers its earliest possible finish, either by continuing its survivor or by starting its first available job. The history with the earlier offer is the \emph{defender}. It maintains the earliest projected finish. The other history is the \emph{selector}. It compares full job lengths using $\preceq$, regardless of how much processing it has already done. We choose these roles anew at each slot boundary, as illustrated in Figure~\ref{fig:histories}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=6.6mm,y=6.2mm,font=\small]
  \foreach \y/\txt in {1/0,0/1}
    \node[anchor=east] at (-.15,\y) {History $\txt$};
  \draw[black!50,thin] (0,-.66)--(15,-.66);
  \foreach \t in {0,4,6,9,15}{
    \draw[black!50,thin] (\t,-.66)--(\t,-.8);
    \node[below,inner sep=1.8pt] at (\t,-.8) {$\t$};
  }
  \foreach \a/\b/\y/\job in {0/6/1/A,4/9/0/B,9/15/0/A}{
    \draw[fill=black!8] (\a,\y-.38) rectangle (\b,\y+.38);
    \node at ({(\a+\b)/2},\y) {$\job$};
  }
  \draw[dashed] (0,-.38) rectangle (4,.38);
  \node at (2,0) {$A$};
  \draw[black!50,thin] (6,.62)--(6,.38) (6,-.38)--(6,-.66) (9,-.38)--(9,-.66) (4,-.38)--(4,-.66);
\end{tikzpicture}
\caption{In the introductory example, history~0 defends until time~6. History~1 discards the dashed attempt, finishes $B$ at~9 and restarts $A$. An optimal offline schedule starts $B$ at~4 and $A$ at~9. Only history~0 has completed $A$ by its offline start.}
\label{fig:histories}
\end{figure}

Write $\best_h(t)$ for the first available job in history $h$ at time $t$ in the order $\preceq$, or $\varnothing$ if none exists. A missing option has finish $+\infty$. The procedure $\textsc{Select}$ below uses the same comparison at a slot boundary and at an interior release.

\begin{algorithm}[H]
\caption{Two simulated schedules, one fair bit}\label{alg:pair}
\begin{algorithmic}[1]
\State Choose $b$ uniformly from $\{0,1\}$. Start both histories idle and execute history $b$.
\For{each release or virtual completion time $t$ in chronological order}
  \State Credit all completions in their respective histories, then reveal all arrivals.
  \If{a completion occurred or both histories were idle before the arrivals}
    \State In each history compare continuing its survivor with starting $\best_h(t)$.
    \State Offer the earlier finish, preferring continuation on a tie.
    \If{neither offer is finite}
       \State Wait for the next release and continue to the next event.
    \EndIf
    \State Choose as $d$ the history offering the earlier finish.
    \State On a tie prefer the history with a survivor, then history $0$.
    \State Set $q\gets 1-d$. History $d$ executes its offer.
  \ElsIf{starting $\best_d(t)$ would strictly advance the defender's finish}
    \State History $d$ switches to $\best_d(t)$.
  \EndIf
  \State $\Call{Select}{q,t}$
\EndFor
\Procedure{Select}{$q,t$}
  \State Let $B=\best_q(t)$.
  \If{$B\ne\varnothing$ and (history $q$ is idle or $k_B$ is smaller than its running key)}
     \State History $q$ starts $B$.
  \EndIf
\EndProcedure
\end{algorithmic}
\end{algorithm}

The two roles remain fixed within a slot. An attempt continues unless a new one replaces it. Each replacement discards all partial processing in that history. A release at the end of a slot is handled in the next slot. The rule uses only the revealed prefix. There are finitely many releases and at most two completions per job, so every active slot ends and the simulation terminates.

\subsection{Which offline jobs can start in a slot?}
Fix an input in $\M$ independently of the coin and fix one optimal offline schedule throughout. An offline start of $J$ is \emph{open} if at least one history has yet to complete $J$ after crediting completions at $u_J$. Only open starts require us to find a completion in the current or a later slot.

\begin{lemma}\label{lem:slot}
In a slot $[s,T)$ the following properties hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The defender completes at $T$, possibly together with the selector. For any job $J$ available in either history at $t\in[s,T)$, we have $T\le t+p_J$.
\item If a job is available to the selector at any time in the slot, the selector runs a job just before $T$. Its key is no larger than the key of every job available to it at any time in the slot.
\item Whenever a history replaces a running attempt, including at a slot boundary, it starts the replacement at its release time.
\end{enumerate}
\end{lemma}
\begin{proof}
At $s$ each history considers the shortest available job and any survivor. The defender therefore offers the earliest possible finish across both histories.

Until the next release, starting a waiting job can only move its finish later. At an interior release every new arrival is available in both histories. The defender takes a strict improvement if one exists, and the selector can only continue or start an available job. Thus the defender's projection never increases and stays no later than all these finishes. This proves (i). Each improving job is strictly shorter than the remaining time of the previous job, so the defender's full length strictly decreases at each switch.

For (ii), at each decision the selector runs a job of minimum key among the running job, if any, and all available jobs. Whenever it has work it stays busy until the end of the slot, and its running key never increases. Between decisions no new job becomes available. The final key therefore satisfies all the comparisons made during the slot.

For (iii), at an interior release no older job can improve the defender's projection or the selector's key, by the arguments for (i) and (ii). At a boundary $s$ the history with a survivor $H$ was the preceding selector, by (i). Any job released before $s$ that is available to this history at $s$ was available to it at some time in the preceding slot. Indeed, its start window is an interval and a completed job never becomes available again. By (ii) the job has key at least $k_H$, so its length is at least $p_H$ and strictly exceeds the remaining time of $H$. Thus neither rule can replace $H$ with this job.
\end{proof}

At an open start $u_J$, job $J$ is available in a history missing its completion. Thus $u_J$ belongs to an active slot $[s,T)$, even if it is strictly between events. By Lemma~\ref{lem:slot}(i),
\[
                 u_J<T\le u_J+p_J .
\]
Two such offline attempts would overlap just before $T$. Hence \emph{at most one open start belongs to each slot}. Other offline starts in the slot concern jobs already completed in both histories.

\subsection{Paying for two copies of the offline schedule}\label{sec:copies}
Let $S$ be the sum of the two histories' rewards. A job completed in both histories contributes two distinct completions to this sum. Our goal is to prove $2\OPT(I)\le3S$.

Make two copies of each offline job $J$, one for each history. If a history has completed $J$ by $u_J$, charge its copy to that completion. We again call this an identity charge. There is at most one per completion. An open start has one or two copies left. We assign these copies together to a single virtual completion, which can belong to either history.

\begin{lemma}\label{lem:assignment}
Each open start of a job $J$ can be assigned to a completion of a job $X\preceq J$ subject to the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each completion receives at most one ordinary assignment.
\item A completion may receive at most one additional assignment. In that case the additional start has just one copy left and the completion has no identity charge.
\end{enumerate}
\end{lemma}

For a completion of $X$, an ordinary assignment costs at most $2w_X$. An identity charge and an additional assignment each cost at most $w_X$, and at most one of them occurs. Thus every completion pays at most $3w_X$ and $2\OPT(I)\le3S$. The difficulty is to ensure that a completion used twice for open starts will never also get an identity charge.

\begin{proof}[Proof of Lemma~\ref{lem:assignment}]
Process the slots in chronological order. A job chosen by the selector can still be running at the end of the slot. We therefore allow one open start to wait for an assignment. We use the following invariant at the start $s$ of a slot, after crediting completions and before choosing roles.

\room{6\baselineskip}
\begin{quote}
At most one earlier open start $J$ is pending. If so, a job $H$ survives from the preceding slot. Its attempt starting at $a_H$ satisfies
\begin{equation}\label{eq:carry}
      H\preceq J,\qquad
      a_H\le u_J\ \ \text{or}\ \ a_H=r_H .
\end{equation}
\end{quote}

If $H$ starts after $u_J$, it must start at release. In this case the other history cannot complete $H$ before $a_H+p_H$. We will use this fact to justify the additional assignment.

Initially no start is pending. Consider a slot $[s,T)$, and denote by $X$ the job completed by its defender at $T$.

\smallskip
\noindent\emph{The pending start can always use the defender's completion.}
Suppose $J$ is pending. If the defender continues $H$, it begins with a key no larger than $k_J$. If it starts a new attempt instead, even in the other history, its length is at most the remaining time $a_H+p_H-s$ of $H$. This is strictly less than $p_H$ because $a_H<s$. Each subsequent switch by the defender strictly decreases the full length, as in the proof of Lemma~\ref{lem:slot}(i). In all cases $X\preceq J$.

\smallskip
\noindent\emph{Passing a start to the selector.}
When we pass a start to the selector, we check that its final attempt has key no larger than the key of the assigned job. If the selector completes at $T$, we make an ordinary assignment to that completion. Otherwise we leave the start pending on this attempt, which survives to the next slot.

For a new open start $K$ in this slot, the selector's final attempt either began by $s\le u_K$ or began at its release. Indeed, a replacement starts at release by Lemma~\ref{lem:slot}(iii), and only a new arrival can end an idle selector's wait inside a slot. For an earlier pending $J$ we pass it back to the selector only when the survivor $H$ was in that history. Either $H$ continues, preserving~\eqref{eq:carry}, or its replacement starts at release, again by Lemma~\ref{lem:slot}(iii).

\smallskip
\noindent\emph{Assignments in the slot.}
Unless specified as additional, every assignment is ordinary. If there is no new open start, assign the pending $J$, if any, to the defender's completion of $X$. Otherwise let $K$ be the unique new open start.

\begin{enumerate}[parsep=4pt]
\item \emph{The selector has yet to complete $K$ at $u_K$.}
Assign any pending $J$ to $X$ and pass $K$ to the selector. Job $K$ is available to the selector at $u_K$, so Lemma~\ref{lem:slot}(ii) gives the key comparison.

\item \emph{The selector has completed $K$ by $u_K$.}
Only one copy of $K$ remains. There are no completions strictly inside the slot, so the selector completed $K$ by $s$. Thus $r_K<s$. The defender has yet to complete $K$, and $s\le u_K\le\ell_K$, so $K$ is available to the defender at $s$.

It follows that $X\preceq K$. Indeed, a defender starting from scratch chooses its best available job. A defender continuing its survivor was the preceding selector, to which $K$ was available at some point in the preceding slot. Its survivor therefore has key no larger than $k_K$ by Lemma~\ref{lem:slot}(ii). Any subsequent change improves the defender's key.

If no $J$ is pending, assign $K$ to $X$. If the survivor carrying $J$ belongs to the selector, assign $K$ to $X$ and pass $J$ back to the selector, whose key can only improve.

Finally, suppose the survivor carrying $J$ belongs to the defender. Assign $J$ to $X$. The selector was free at $s$. If $X$ was ever available to the selector in $[s,T)$, its final key is at most $k_X\le_{\rm lex} k_K$ by Lemma~\ref{lem:slot}(ii), so pass $K$ to the selector. Otherwise make $K$ an \emph{additional} assignment to the defender's completion of $X$.
\end{enumerate}

\room{11\baselineskip}
\noindent\emph{Why the additional assignment is allowed.}
We must show that in the last case the completion of $X$ has no identity charge. Recall that the selector was free at $s$ and never had $X$ available in $[s,T)$.

First suppose the selector had completed $X$ by $s$. The defender's successful attempt on $X$ then started strictly after its release, since $r_X+p_X\le s<T=a_X+p_X$. The defender entered the slot with the survivor carrying $J$, and any replacement would start at its release. Hence $X$ is that unchanged survivor. Now~\eqref{eq:carry} gives $a_X\le u_J$, and $X\preceq J$ gives $p_X\le p_J$. Therefore
\[
                   u_J+p_J\ge a_X+p_X=T.
\]
But $u_J<s\le u_K<T$, contradicting feasibility of the two offline attempts.

Thus the selector had not completed $X$ by $s$. Since $r_X<T$, it would have had $X$ available at $\max\{s,r_X\}<T$ if the start window reached that time. It follows that $\ell_X<s$. The selector was free at $s$ and can never complete $X$, and the offline schedule cannot start $X$ at or after $T$. In particular there is no identity charge to this completion.

We use only completions at $T$ for the assignments made in this slot. If both histories finish at $T$, their completions are distinct even if they finish the same job. The construction leaves at most one start pending and verifies~\eqref{eq:carry} for it. A pending start requires a survivor and hence another active slot. Since the simulation is finite, every open start is eventually assigned exactly once.
\end{proof}

For the fixed input, Lemma~\ref{lem:assignment} and the two-copy count give
\[
        \E[\ALG(I)]=\frac{S}{2}\ge\frac{\OPT(I)}{3}.
\]
Only the initial choice is random. In particular, we used the same offline schedule for both histories.

\subsection{Why the factor three is tight for this pair}\label{sec:example}
The additional assignment in Lemma~\ref{lem:assignment} can occur even on five jobs. Fix $0<\varepsilon\le1$ and use the row order below for identifiers.
\begin{center}
\begin{tabular}{@{}crrrc@{}}
\toprule
Job & Release $r_j$ & Length $p_j$ & Latest start $\ell_j$ & Weight $w_j$\\
\midrule
$D$   &   0 & 200 &   0 & $\varepsilon$\\
$J_0$ & 180 & 101 & 180 & 1\\
$A$   & 190 & 100 & 382 & 1\\
$J_1$ & 281 & 101 & 281 & 1\\
$B$   & 285 &  99 & 285 & 1\\
\bottomrule
\end{tabular}
\end{center}
The input belongs to $\D$. Take $f(p)=1$ for $0<p\le101$ and $f(p)=\varepsilon$ for $p>101$. Both histories start $D$. History~0 defends its finish at time~200, while history~1 switches to $J_0$ at~180 and then to $A$ at~190. At~200, history~1 can finish $A$ at~290, earlier than a new start of $A$ in history~0 would finish. History~1 therefore defends, and history~0 starts $A$. Neither history takes $J_1$. At~285 only history~0 switches to $B$.

At~290, history~1 completes $A$ and has no work left. History~0 can finish $B$ at~384, earlier than restarting $A$ would finish. By~384 the start window of $A$ has closed. History~0 earns $\varepsilon+1$ and history~1 earns $1$.

Offline, start $J_0,J_1,A$ at $180,281,382$, respectively. This is optimal since the tight jobs $D,J_0$ overlap, as do the tight jobs $J_1,B$. At~200 the proof of Lemma~\ref{lem:assignment} leaves $J_0$ pending on $A$. At~290 it assigns both copies of $J_0$ to $A$ and leaves $J_1$ pending on $B$. The offline start of $A$ at~382 gives an identity charge to the completion of $A$ in history~1. Since $B$ had already expired in history~1 by~290, both copies of $J_1$ and the remaining copy of $A$ go to the completion of $B$ at~384. Thus each of the two unit-weight completions pays for three copies. The expected ratio is $(2+\varepsilon)/6$, which tends to $1/3$ as $\varepsilon$ decreases to zero. This proves tightness for Algorithm~\ref{alg:pair}.

\section{An upper bound for every pair}\label{sec:upper}
The five jobs in Section~\ref{sec:example} exploit the switching decisions of Algorithm~\ref{alg:pair}. For an arbitrary pair, we use tight jobs. We first release mutually overlapping jobs of increasing weight. Whenever one of these intervals ends, except for the last, we release another job of the maximum weight. If either policy completes a job from the first set before the last of these intervals ends, we omit all arrivals from the first such completion onward. This leaves one policy committed to a relatively light job. Otherwise neither policy can complete two jobs. The choice of where to stop will use the two policies but will be independent of the bit.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:bit}]
Fix an integer $m\ge2$ and any $\eta>0$. We construct one list of $2m-1$ tight jobs. Its nonempty arrival prefixes form a finite menu. Even if both policies know this menu and the function $f(p)=e^{-p}$ for $p>0$ in advance, some prefix has expected ratio at most $2^{1/m}/2$. Only the actual stopping position is hidden. All lengths will lie in $[L,(1+\eta)L]$ for some $L>0$.

\smallskip
\noindent\emph{Choosing the weights.}
Write $c=2^{1/m}$ and $a_i=c^i-1$ for $0\le i\le m$. Thus $a_0=0$, $a_m=1$, and
\begin{equation}\label{eq:prices}
                  1+a_i=c(1+a_{i-1})\qquad (1\le i\le m).
\end{equation}
We measure weights in units of $e^{-L}$, which preserves all reward ratios. In these units the first $m$ jobs $A_1,\ldots,A_m$ have weights $a_1,\ldots,a_m$, and the remaining jobs $B_1,\ldots,B_{m-1}$ each have weight~$1$. The choice in~\eqref{eq:prices} makes the same factor $c$ work at every possible stop.

\smallskip
\noindent\emph{Realizing the weights and intervals.}
Choose $L>0$ large enough that $-\log a_1\le\eta L$, and put $\delta=L/(2m)$. For $1\le i\le m$ let $A_i$ have length $p_i$, finish $F_i$ and release $r_i$ given by
\[
        p_i=L-\log a_i,\qquad F_i=p_1+(i-1)\delta,\qquad r_i=F_i-p_i .
\]
All lengths are in the desired range, and $e^{-p_i}=a_i e^{-L}$. Releases increase strictly from $r_1=0$, and $r_m=F_1+(m-1)\delta-L<F_1$. Hence all the $A_i$ overlap. At $F_j$ for $1\le j<m$ release $B_j$ of length $L$. Since $F_{m-1}-F_1<L$, all the $B_j$ overlap and none can finish by $F_{m-1}$. Every job must start at release. Use the same identifiers on all prefixes.

Let $I_0$ end with the release of $A_m$, and for $1\le j<m$ let $I_j$ end with the release of $B_j$. In normalized weights,
\[
                    \OPT(I_j)=1+a_j\qquad(0\le j<m).
\]
For $j=0$ take $A_m$ alone. For $j\ge1$ take $A_j$ followed immediately by $B_j$. At most one job from each set can be completed, and only $A_i$ with $i\le j$ can finish in time to precede any $B$ job in $I_j$.

\smallskip
\noindent\emph{One prefix for both policies.}
Simulate the two deterministic policies on the full list. Let $h$ be the smallest index $i<m$ for which either policy completes $A_i$. Set $h=m$ if there is no such index. On $I_{h-1}$ we claim that the sum of their normalized rewards is at most $1+a_h$.

\begin{enumerate}
\item If $h=1$, one policy completes $A_1$ even on $I_0$. Its execution before $F_1$ is unchanged, and the completion precedes the release of $B_1$ on the full list. This policy earns $a_1$ and the other earns at most $1$.
\item If $1<h<m$, neither policy has earned anything through $F_{h-1}$. On the full list one policy runs $A_h$ uninterrupted through the release of $B_{h-1}$ at $F_{h-1}$. Its decision at that time is the same on $I_{h-1}$. Hence it misses the only start time of $B_{h-1}$ and can earn at most $a_h$ on this prefix. The other policy can earn at most $1$, since no job can start strictly after $F_{h-1}$.
\item If $h=m$, take the full list. Neither policy has completed any job by $F_{m-1}$, including completions at this time. Each can still earn at most $1$, and $2=1+a_m$.
\end{enumerate}

These arguments allow waiting and voluntary interruptions at any time, since a tight job cannot be recovered once its start is missed. By~\eqref{eq:prices} the expected ratio on the selected prefix is at most
\[
          \frac{1+a_h}{2(1+a_{h-1})}=\frac{2^{1/m}}{2}.
\]
For every target above $1/2$, choosing $m$ sufficiently large puts this bound below the target. The function is the same for every $m$ and $\eta$.
\end{proof}

\paragraph{Open question.}
For deterministic algorithms, allowing arbitrary slack leaves the optimal ratio at $1/4$. With one fair bit, Fung, Poon and Zheng~\cite[Theorem~3.4]{FPZ} guarantee $1/2$ on D-benevolent intervals. With arbitrary slack, can a different pair of policies guarantee more than $1/3$ on every D-benevolent input?

\paragraph{Use of AI and verification status.}
OpenAI Codex generated this manuscript and contributed to the design of the algorithms, proofs and hard instances. Separate GPT-6.3 Astra sessions reviewed fixed versions of the mathematical arguments for the two guarantees, the five-job example and the one-bit upper bound. These reviews preceded this exposition. Independent human verification of the full manuscript is still pending.

\end{document}